\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{pdftitle={The Riemann hypothesis analogue for Ono's extended zeta polynomials},pdfauthor={Christopher D. Long}}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\D}{\mathcal D}

\newcommand{\lc}{\operatorname{lc}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\title{The Riemann hypothesis analogue\\for Ono's extended zeta polynomials}
\author{Christopher D. Long\thanks{ORCID \href{https://orcid.org/0009-0002-7614-381X}{0009-0002-7614-381X}.}}
\date{5 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove the Riemann hypothesis analogue that Katsuhiko Ono conjectured for extended zeta polynomials in coding theory. For every integer $m\ge0$ and every real $\alpha\ge2$, each zero of $P_\alpha^{(m)}(T)$ has modulus $1/\sqrt\alpha$. Under $T=\alpha^{-s}$ this is the critical line $\operatorname{Re}(s)=1/2$. We prove the Type I endpoint in every degree and use an evolution equation in $z+1/z$ to propagate the unit-circle property through the remaining interval. The negative parameters admitted by Ono's introductory formulation fail already at $m=1$.
\end{abstract}

\section{The statement and its normalization}
Duursma introduced zeta functions for linear codes \cite[Section~9]{duursma99} and formulated a Riemann hypothesis analogue for self-dual codes \cite{duursma01}. In the variable $T$, the predicted zeros lie on the circle of radius $q^{-1/2}$, where $q$ is the size of the alphabet. Katsuhiko Ono replaced $q$ by a real parameter in a family motivated by formulas for Type I and Type III zeta polynomials \cite{ono}. His doctoral thesis also concerns this family \cite{thesis}. In Theorem~1.1 of \cite{ono}, he proved the case $\alpha=9/4$ by expressing the normalized polynomial in terms of a Gegenbauer polynomial. Our parameter evolution connects his normalized value $a=2$ to the Type I endpoint $a=3/\sqrt2$.

For $0\le k\le 2m$, set
\[
 w_k=\frac{(3m-k)!(m+k)!}{(3m)!\,m!},
 \qquad R_{m,a}(z)=\sum_{k=0}^{2m}w_k [v^k](1+av+v^2)^m z^k .
\]
Here $[v^k]$ extracts a coefficient. Ono's original $P_\alpha^{(m)}(T)$ has the same weights applied to $(1+3v+\alpha v^2)^m$. This follows by expanding the latter trinomial in the definition on page 35 of \cite{ono}. In particular,
\begin{equation}
 P_\alpha^{(m)}(T)=R_{m,3/\sqrt\alpha}(\sqrt\alpha\,T)\qquad(\alpha>0).
 \label{eq:scale}
\end{equation}
\begin{theorem}\label{thm:ono}
For every integer $m\ge0$ and every real $|a|\le3/\sqrt2$, all zeros of $R_{m,a}$ lie on the unit circle. Consequently every zero of $P_\alpha^{(m)}$ has modulus $1/\sqrt\alpha$ for each real $\alpha\ge2$.
\end{theorem}
Ono states the normalized conjecture in Section 3.1 of \cite{ono} for $0<|a|\le 3/\sqrt2$. The theorem includes $a=0$ by polynomial extension. Conjecture 1.1 on page 35 prints $2\le|\alpha|$ together with the radius $1/\sqrt\alpha$. A radius must be nonnegative real. Even assigning the radius $1/\sqrt{|\alpha|}$ fails for every $\alpha<0$ at $m=1$. Indeed $P_\alpha^{(1)}(T)=1+2T+\alpha T^2$ has two real roots of opposite signs whose sum is $-2/\alpha\ne0$. They have different moduli.

The case $m=0$ is constant. For $m\ge1$, symmetry of the weights and coefficients yields a unique monic $Q_{m,a}$ of degree $m$ with
\begin{equation}
 R_{m,a}(z)=z^m Q_{m,a}(z+z^{-1}).\label{eq:trace}
\end{equation}
Indeed $z^j+z^{-j}$ is a monic polynomial of degree $j$ in $x=z+z^{-1}$ for $j\ge1$. Each root $x$ of $Q$ gives the factor $z^2-xz+1$ of $R$. Its two roots belong to the unit circle exactly when $x\in[-2,2]$, including the repeated roots at $x=\pm2$.

\section{The differential equation in the parameter}
Write $M=m(2m+1)$, $K=(2m+1)(a^2-4)$, and let subscripts on $Q$ denote derivatives. The equation we use is
\begin{align}
 KQ_a={}&(x-a)(x^2-4)Q_{xx}\nonumber\\
 &+\bigl((m+2)x^2-ax-4(m+1)\bigr)Q_x+M(a-x)Q .\label{eq:pde}
\end{align}
To derive it, put $F=(1+az+z^2)^m$, $c_k=[z^k]F$ and $r_k=w_kc_k$. Direct differentiation gives
\[
 (a^2-4)F_a=z(a+2z)F_z-4mzF.
\]
At coefficient $k$, the right side is $ak c_k-2(2m-k+1)c_{k-1}$. Applying the weights and clearing the denominator of $w_k/w_{k-1}$ gives
\begin{align*}
 (3m-k+1)(a^2-4)r'_k={}&ak(3m-k+1)r_k\\
 &-2(2m-k+1)(m+k)r_{k-1}.
\end{align*}
At $k=0$ the absent coefficient is zero. Average this equation with its reflection $k\mapsto2m-k$, using $r_{2m-k}=r_k$. With missing end coefficients set to zero, one obtains
\begin{align}
 K r'_k={}&-(k+1)(3m-k)r_{k+1}
 +a\bigl(M-(k-m)^2\bigr)r_k\nonumber\\
 &-(2m-k+1)(m+k)r_{k-1}.\label{eq:tridiag}
\end{align}
For clarity, put $q=z^{-m}R$ and $\theta=z\partial_z$. In centered coordinates $j=k-m$, the coefficients sent from $z^j$ to $z^{j\pm1}$ are $j^2\pm(m+1)j-M$. Thus \eqref{eq:tridiag} is
\[
 K q_a=(x-a)(\theta^2-M)q+(m+1)(z-z^{-1})\theta q.
\]
In \eqref{eq:trace}, $\theta q=(z-z^{-1})Q_x$ and $\theta^2 q=(x^2-4)Q_{xx}+xQ_x$. Substitution gives \eqref{eq:pde} for all $a$, including both zeros of $K$ as a polynomial identity.

\begin{proposition}\label{prop:flow}
Fix $a_0>2$. If all roots of $Q_{m,a_0}$ belong to $[-2,2]$, then all roots of $Q_{m,a}$ belong to $[-2,2]$ for every $2\le a\le a_0$.
\end{proposition}
The direction of the parameter is essential. We evolve with $t=a_0-a$ and first stop at any chosen $a_1>2$. On this compact parameter interval the time-dependent coefficients are bounded. Put
\[
 A=(x-a)(x^2-4),\qquad B=(m+2)x^2-ax-4(m+1).
\]
The equation for an arbitrary initial polynomial is
\begin{equation}
 p_t=-\{A p_{xx}+B p_x+M(a-x)p\}/K.\label{eq:reverse}
\end{equation}
Applied to $x^k$, the numerator has coefficient $(k-m)(k+2m+1)$ at $x^{k+1}$. It thus preserves the space of polynomials of degree at most $m$. On this space the evolution is a linear isomorphism at each time by existence and uniqueness for the forward and backward equations.

\section{Root collisions, boundary contact and limits}
\begin{proof}[Proof of Proposition~\ref{prop:flow}]
Start \eqref{eq:reverse} at a monic polynomial with $m$ distinct roots in $(-2,2)$. As long as its degree and these conditions persist, label the roots $x_1<\cdots<x_m$. Set $\sigma=A/K$, $\beta=B/K$, and $S_i=\sum_{j\ne i}(x_i-x_j)^{-1}$. At a simple root, $p_{xx}/p_x=2S_i$. Differentiating $p(t,x_i(t))=0$ gives
\[
 \dot x_i=2\sigma(x_i)S_i+\beta(x_i).
\]
In this time direction $\sigma(x)>0$ in $(-2,2)$. For the squared product of gaps $\Delta=\prod_{i<j}(x_i-x_j)^2$,
\begin{align*}
 \frac{d}{dt}\log\Delta
 &=2\sum_i S_i\dot x_i\\
 &=4\sum_i\sigma(x_i)S_i^2+
 2\sum_{i<j}\frac{\beta(x_i)-\beta(x_j)}{x_i-x_j}
 \ \ge\ -m(m-1)L ,
\end{align*}
where $L=\max |\partial_x\beta|$ on $[a_1,a_0]\times[-2,2]$. Hence $\Delta(t)\ge\Delta(0)e^{-m(m-1)Lt}$. Every gap is at most $4$, so each gap stays bounded away from zero. This includes possible collisions at the boundary. For $m=1$ there are no gaps.

There can be no degree loss at a first exit time. All coefficients remain finite under the linear evolution. While the roots are bounded, every coefficient is bounded in absolute value by a constant depending only on $m$ times the absolute leading coefficient, by the elementary symmetric formulas. A vanishing limiting leading coefficient would therefore give the zero polynomial, contrary to invertibility. Thus the roots extend to the first putative contact as simple, differentiable roots. At $\pm2$ we have $\sigma=0$ and
\[
 \beta(-2)=\frac{4+2a}{K}>0,\qquad
 \beta(2)=\frac{4-2a}{K}<0.
\]
The separated roots have bounded $S_i$, so these are the velocities at contact. Arrival at the left boundary from the interior requires a nonpositive left derivative, and arrival at the right boundary requires a nonnegative one. Both are excluded. This proves persistence up to $a_1$.

For a monic initial $Q_{m,a_0}$ with repeated or boundary roots, approximate its multiset by distinct roots in $(-2,2)$. The corresponding evolved polynomials converge coefficientwise by continuous dependence. Their limit is $Q_{m,a}$ by uniqueness and is monic by construction. After division by their leading coefficients, which tend to $1$, the approximations are monic with roots in the compact set $[-2,2]$. This class is closed by compactness of the ordered $m$-tuples and continuity of the coefficients. Hence the limiting roots also lie there. Finally, take $a\downarrow2$ in the monic family $Q_{m,a}$ using the same closure argument. This step uses no division by $K(2)$.
\end{proof}

\section{The endpoint in every degree}
Let $a_*=3/\sqrt2$, $U(v)=1+a_*v+v^2$, and $\eta=e^{\pi\ii/4}$. We adapt the Type I square-integral and Euler-operator argument of \cite[Sections~4.1--4.3]{typei}. In the coding application $m=2k-1$. The calculation below applies directly to $U^m$ for every integer $m\ge1$. A beta integral evaluated term by term yields
\begin{equation}
 R_{m,a_*}(z)=\frac{(4m+1)!}{(3m)!\,m!}\,
 z^{3m+1}\int_0^\infty\frac{v^m U(v)^m}{(v+z)^{4m+2}}\dd v
 \qquad(z>0).\label{eq:beta}
\end{equation}
Indeed the term $v^{m+k}$ integrates to $z^{k-3m-1}(m+k)!(3m-k)!/(4m+1)!$. Direct expansion gives
\[
 (1+\eta v)^4-(1+\bar\eta v)^4=4\ii\sqrt2\,vU(v).
\]
Change variables by $u=(1+\eta v)/(1+\bar\eta v)$ and $y=(\eta-z)/(1-\eta z)$. The $u$ endpoints are $1$ and $\ii$. With $w=\eta-\bar\eta u$,
\[
 v=(u-1)/w,\quad \dd v=(\eta-\bar\eta)\dd u/w^2,\quad
 v+z=-\frac{(1-\eta z)(1-\bar\eta yu)}{w}.
\]
Also $1+\bar\eta v=(\eta-\bar\eta)/w$. All powers of $w$ cancel in \eqref{eq:beta}. Put $D(y)=(1-\eta y)(1-\bar\eta y)=1-\sqrt2\,y+y^2$ and
\[
 S(y)=\int_1^{\ii}\frac{(1-u^4)^m}{(1-\bar\eta yu)^{4m+2}}\dd u .
\]
Since $z=(\eta-y)/(1-\eta y)$ and $1-\eta z=(1-\eta^2)/(1-\eta y)$, the resulting identity is
\begin{equation}
 (1-\eta y)^{2m}R_{m,a_*}\!\left(\frac{\eta-y}{1-\eta y}\right)
 = c_m D(y)^{3m+1} S(y),\qquad c_m\ne0 .\label{eq:cayley}
\end{equation}
For $y\ne0$ the integrand has only one possible finite pole in $u$. Its residue vanishes since the numerator degree $4m$ is less than $4m+1$. It has a rational primitive obtained by termwise integration around that pole. The definite integral is rational in $y$, and \eqref{eq:cayley} continues as a rational identity from the image of $z>0$. At $y=0$ the integrand is polynomial.

For $|y|<1$ use radial paths from $1$ to $0$ and from $0$ to $\ii$ and expand the denominator. The coefficient at $y^j$ is, up to one nonzero factor independent of $j$,
\[
 \sin((j+1)\pi/4)\binom{4m+1+j}{j}
 \int_0^1 r^j(1-r^4)^m\dd r .
\]
Here $(\ii^{j+1}-1)\bar\eta^j=2\ii\eta\sin((j+1)\pi/4)$. The integral is $m!/[4((j+1)/4)_{m+1}]$ with $(b)_s=b(b+1)\cdots(b+s-1)$. Its denominator removes exactly $j+1,j+5,\ldots,j+4m+1$ from the binomial numerator. Thus, with $E=y\partial_y$ and $J=\{1,\ldots,4m+1\}\setminus\{1,5,\ldots,4m+1\}$,
\begin{equation}
 S(y)=c'_m\prod_{h\in J}(E+h)\frac1{D(y)},\qquad c'_m\ne0 .\label{eq:euler}
\end{equation}
This follows from $[y^j]D^{-1}=\sin((j+1)\pi/4)/\sin(\pi/4)$ and equality of the power series at zero.

\section{Real zeros of the endpoint numerator}
\begin{lemma}\label{lem:euler}
Let $s\ge1$ be an integer and $p$ a nonzero real polynomial with only real zeros. Suppose $d=2s-\deg p>0$ and $0<h\le d$. The numerator of $(E+h)(p/D^s)$ over $D^{s+1}$ has only real zeros and shares no zero with $D$.
\end{lemma}
\begin{proof}
The numerator is $N_h=(yp'+hp)D-sypD'$. At a zero $\xi$ of $D$ its value is $-s\xi p(\xi)D'(\xi)\ne0$, since the zeros of $D$ are nonreal, simple and nonzero. When $0<h<d$, the function $g(y)=|y|^h p(y)/D(y)^s$ tends to zero at $0$ and at infinity on each open half-line. Its derivative there is $|y|^h (E+h)(p/D^s)/y$.

On a half-line with $k$ distinct zeros of $p$ of total multiplicity $n$, differentiation retains $n-k$ zeros at these points. Each of the $k+1$ intervening or exterior intervals yields one additional zero of $g'$: $g$ has constant nonzero sign inside and tends to zero at both ends, so $|g|$ attains an interior maximum. This argument includes the case $k=0$. A zero of $p$ at the origin of order $r$ is retained with that order, since the lowest coefficient is multiplied by $r+h$. Together these account for $\deg p+2$ real zeros. The coefficient at this degree in $N_h$ is $(h-d)\lc(p)\ne0$, so the count is exhaustive.

As $h\uparrow d$, $N_h$ converges coefficientwise to a nonzero polynomial, by the pole evaluation above. A disk around a nonreal limiting zero, disjoint from the real line and with zero-free boundary, would contain zeros of the approximants by Rouch\'e's theorem. Thus the equality case allows a degree drop and still preserves real-rootedness.
\end{proof}

Apply the factors in \eqref{eq:euler} in increasing order. At infinity,
\[
 D(y)^{-1}=\sum_{j\ge1}
 \frac{\sin((j-1)\pi/4)}{\sin(\pi/4)}\,y^{-j}.
\]
Before the factor $E+h$, every coefficient with $j<h$ has vanished. Those with $j\equiv1\pmod4$ were zero initially. Every other $j<h$ was removed by $E+j$, because $E$ acts on $y^{-j}$ by $-j$. Thus the current order of decay is at least $h$. The lemma applies inductively from $p=1$, $s=1$. Exactly $3m$ factors are used and both poles survive at each step. Consequently $D^{3m+1}S$ is a nonzero constant times a real polynomial with all zeros real.

By \eqref{eq:cayley}, finite real zeros map to the unit circle under $z=(\eta-y)/(1-\eta y)$, since $|\eta-y|=|1-\eta y|$ for real $y$. The only point of the $z$-sphere with preimage $y=\infty$ is $z=\bar\eta$, also on the circle. The pole $y=\bar\eta$ maps to infinity and cannot correspond to a finite zero. This proves the endpoint for both parities of $m$.

\section{The central interval and completion}
For integers $p,N\ge0$ define the coefficient transform
\[
 \D_{p,N}\!\left(\sum_{j=0}^N f_jz^j\right)
 =\sum_{j=0}^N(p+j)!(p+N-j)!f_jz^j.
\]
The circle-preservation statement follows from the linear-factor argument of \cite[Section~2, Lemma~3]{typei}. That section also identifies the binomial symbol giving the result via Grace--Szeg\H{o} convolution \cite{lamprecht}. We include the direct multiplicity count here. Suppose a degree-$N$ input is built by adjoining unit-circle factors $1+cz$, $|c|=1$, one at a time. If $H=\D_{p,N}f$, then coefficient comparison gives
\[
 \D_{p,N+1}((1+cz)f)
 =(p+N+1-\theta)H+cz(p+1+\theta)H,qquad \theta=z\partial_z.
\]
Inductively assume all $N$ roots of $H$ lie on the circle. On putting $z=e^{2\ii t}$ we can write $H(z)=\kappa e^{\ii Nt}h(t)$ with real $h$ and constant $\kappa\ne0$: each linear factor is a constant phase times $e^{\ii t}$ times a real sine. Write $c=e^{-2\ii\gamma}$, and put $L=2p+N+2$. After division by a nonzero factor, the expression above becomes
\[
 L\cos(t-\gamma)h(t)+\sin(t-\gamma)h'(t)
 =\sin^{1-L}(t-\gamma)\frac{d}{dt}\bigl[\sin^L(t-\gamma)h(t)\bigr]
\]
in $(\gamma,\gamma+\pi)$. If $h$ has total interior multiplicity $n$ at $k$ distinct zeros, the differentiated product retains $n-k$ of these zeros. The product vanishes at both endpoints, so Rolle's theorem gives at least $k+1$ additional interior zeros. The endpoints represent one point of the circle. If $h$ has a zero there of order $v$, the left expression has order $v$ at $t=\gamma$ with first coefficient multiplied by $L+v$. Thus $n+1+v=N+1$ circle zeros are accounted for, including multiplicities. The leading coefficient stays nonzero. Induction from a constant proves the transform preserves the circle for every degree.

For $|a|\le2$ the factors of $1+az+z^2$ have unit-circle roots. Use the transform with $p=m$, $N=2m$ on $(1+az+z^2)^m$ and divide by $(3m)!\,m!$. The answer is $R_{m,a}$, including $a=0$ and $a=\pm2$.

The endpoint and Proposition~\ref{prop:flow} give $2<a\le3/\sqrt2$. Finally $R_{m,-a}(z)=R_{m,a}(-z)$ by the defining coefficients. This gives the negative normalized parameters and completes Theorem~\ref{thm:ono} by \eqref{eq:scale}.\hfill$\square$

\paragraph{Verification and provenance.}
An independent elimination check covers the entire half-line $\alpha\ge2$ for each $1\le m\le12$. For the monic trace polynomial defined by $P_\alpha^{(m)}(T)=T^m q(T^{-1}+\alpha T)$, the verifier computes the discriminant of $q$ and its resultant with $x^2-4\alpha$. After substituting $\alpha=2+t$ and normalizing to be monic, both polynomials have strictly positive coefficients in these degrees. Thus no roots collide or cross the moving endpoints after the initial exact count at $\alpha=2$. The \href{https://github.com/long-mathematics/ono-extended-zeta-polynomials}{research repository} contains the program and the audit. Under the contributor's direction, OpenAI ChatGPT developed the proof and OpenAI Codex audited it, prepared the manuscript and wrote the verification software. The contributor reports that no part of the contribution has been checked and understood by a human.

\end{document}